\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title[Admissibility of elementary carpets]{Admissibility of elementary carpets\\ and reduction to rank one}
\author{Chris Ozols}
\date{December 24, 2026}
\subjclass[2020]{20G15 (primary), 20H25 (secondary)}
\keywords{Chevalley group, elementary carpet, closed net, transvection, Kourovka Notebook}

\begin{document}

\begin{abstract}
We give a negative answer to Problem 15.46 of the Kourovka Notebook, posed by V.~M.~Levchuk. Let $R=\mathbb F_3[x]$. In $\mathrm{SL}_3(\mathbb F_3(x))$ we take the parameter group $\mathbb F_3+x^2R$ at the root $12$ and $xR$ at the other five roots. Every subcarpet of rank one is admissible, but the group generated by the six prescribed subgroups contains $I+tE_{12}$ for every $t\in R$. The counterexample in matrix form has been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

V.~M.~Levchuk posed the following two problems in the Kourovka Notebook~\cite[pp.~24, 92]{Kou}.
\begin{quote}
\textbf{7.28.} Let $G(K)$ be the Chevalley group over a commutative ring $K$ associated with the root system $\Phi$ as defined in (R.\,Steinberg, \textit{Lectures on Chevalley groups}, Yale Univ., New Haven, Conn., 1967). This group is generated by the root subgroups $x_r(K)$, $r\in\Phi$. We define an \textit{elementary carpet} of type $\Phi$ over $K$ to be any collection of additive subgroups $\{\mathfrak A_r\mid r\in\Phi\}$ of $K$ satisfying the condition
\[
 c_{ij,rs}\mathfrak A_r^i\mathfrak A_s^j\subseteq\mathfrak A_{ir+js}
 \qquad\text{for }r,s,ir+js\in\Phi,\quad i>0,\quad j>0,
\]
where $c_{ij,rs}$ are constants defined by the Chevalley commutator formula and $\mathfrak A_r^i=\{a^i\mid a\in\mathfrak A_r\}$. What are necessary and sufficient conditions (in terms of the $\mathfrak A_r$) on the elementary carpet to ensure that the subgroup $\langle x_r(\mathfrak A_r)\mid r\in\Phi\rangle$ of $G(K)$ intersects with $x_r(K)$ in $x_r(\mathfrak A_r)$? See also 15.46.
\end{quote}
\begin{quote}
\textbf{15.46.} Can the question 7.28 on conditions for admissibility of an elementary carpet $\mathfrak A = \{\mathfrak A_r\mid r\in\Phi\}$ be reduced to Lie rank 1 if $K$ is a field? A carpet $\mathfrak A$ of type $\Phi$ of additive subgroups of $K$ is called \textit{addmissible} if in the Chevalley group over $K$ associated with the root system $\Phi$ the subgroup $\langle x_r(\mathfrak A_r)\mid r\in\Phi\rangle$ intersects $x_r(K)$ in $x_r(\mathfrak A_r)$. More precisely, is it true that the carpet $\mathfrak A$ is admissible if and only if the subcarpets $\{\mathfrak A_r,\,\mathfrak A_{-r}\}$, $r\in\Phi$, of rank 1 are admissible? The answer is known to be affirmative if the field $K$ is locally finite (V.\,M.\,Levchuk, \textit{Algebra and Logic}, \textbf{22}, no.\,5 (1983), 362--371).
\end{quote}

We answer Problem 15.46. The constants in 7.28 are those of the Chevalley commutator formula, so the conditions apply only to nonopposite roots, $r+s\ne0$ \cite[\S3, Lemma~15 and its corollary]{St}. We test each opposite pair in the subgroup generated by that pair alone. If the whole carpet is admissible, then so is each pair, since passing to this subgroup cannot introduce new root elements. The converse fails.

Let $x$ be an indeterminate, $R=\mathbb F_3[x]$ and $K=\mathbb F_3(x)$. Write $ij$ for the root $e_i-e_j$ of $A_2$ and $x_{ij}(t)=I+tE_{ij}$ for the corresponding element of $\mathrm{SL}_3(K)$, where $E_{ij}$ is a matrix unit. For $S\subseteq K$ put $x_{ij}(S)=\{x_{ij}(t)\mid t\in S\}$.

\begin{theorem}\label{thm:main}
Put
\[
 A_{12}=\mathbb F_3+x^2R,\qquad A_{21}=A_{13}=A_{31}=A_{23}=A_{32}=xR,
 \qquad \Gamma=\langle x_{ij}(A_{ij})\mid i\ne j\rangle .
\]
The six groups $A_{ij}$ are nonzero and form an elementary carpet of type $A_2$ over $K$. All its subcarpets of rank one are admissible, whether tested in $\mathrm{SL}_3(K)$, $\mathrm{SL}_2(K)$ or $\mathrm{PSL}_2(K)$. But
\[
 \Gamma\cap x_{12}(K)=x_{12}(R).
\]
In particular $x_{12}(2x)\in\Gamma$ and $2x\notin A_{12}$.
\end{theorem}

\subsection*{Background}
Admissible carpets are also called \emph{closed}. Levchuk~\cite[\S4]{Lev} characterized them over locally finite fields. Our field is not locally finite, since $x$ generates a subfield containing all the distinct powers of $x$.

A carpet of type $A_{n-1}$ is an \emph{elementary net} of order $n$. For $n=3$ over a commutative ring with identity, V.~A.~Koibaev~\cite[Corollary, p.~389]{K12} excluded new transvections at $ij$ if the pair $A_{ij},A_{ji}$ can be completed to a net, that is, if diagonal groups can be added on these indices so that $A_{pr}A_{rq}\subseteq A_{pq}$ holds even for repeated indices.

Koibaev~\cite[Theorem~1]{K19} proved the reduction to rank one for $n\ge3$ over a discrete valuation ring $D$ with fraction field of odd characteristic, provided each $\sum_{k\ne i,j}A_{ik}A_{kj}$, $i\ne j$, is an ideal of $D$. Here the sum denotes the additive group generated by the products. In our example the sum for $12$ is $A_{13}A_{32}=x^2R$, since $x^2f=x(xf)$ for $f\in R$. If it were an ideal of such a $D\subseteq K$ containing the $A_{ij}$, then $x^2D\subseteq x^2R$, so $D\subseteq R$. But $x\in D$ gives $R\subseteq D$, and $R$ has distinct maximal ideals $(x)$ and $(x-1)$, whereas a discrete valuation ring is local.

In the nonclosed examples of Koibaev~\cite[\S5]{K11} and of S.~K.~Kuklina, A.~O.~Likhacheva and Ya.~N.~Nuzhin~\cite[\S4 and Remark~2]{KLN}, one opposite pair already fails to be closed. Taking $p=12$, $I=x^2R$ and $J=\mathbb F_3 x$ over $R$ in~\cite[(4.2)]{KLN} gives our $A_{12}$, but $R$ at $21$ and $x^2R$ elsewhere. Both groups of that pair contain $1$, so the pair generates $x_{12}(1)x_{21}(-1)x_{12}(1)$, with block $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. Conjugating $x_{21}(x)$ by this matrix gives $x_{12}(-x)$.

Nuzhin~\cite[Theorem~1]{N23}, \cite[Theorems~1 and~2]{N26} answered Problem 19.63 by proving that over a commutative ring with identity the inclusions
\[
 A_r^2 A_{-r}\subseteq A_r\qquad(r\in\Phi)
\]
suffice for closedness. Here $A_r^2$ is the set of squares as in 7.28. The symplectic case was completed in~\cite{N26}. In Theorem~\ref{thm:main} we have $1\in A_{12}$ and $x\in A_{21}$ but $1^2\cdot x\notin A_{12}$. This also rules out completing this pair, since $A_{12}A_{21}A_{12}\subseteq A_{11}A_{12}\subseteq A_{12}$ would follow.

Koibaev~\cite[pp.~36, 39--40]{K11} used degrees to prove that two additive subgroups of $xD[x]$ over an integral domain $D$ form a closed pair. Nuzhin~\cite[Lemma~8]{N26b} treated polynomials with zero constant term in several variables over a field. Ferudun~\cite[Lemma~3.1]{Fer} compared degrees in a column when both groups are $Fx$ over a field $F$. Here we allow constants on one side.

Koibaev~\cite[\S3, $m=2$, $n=3$]{K18} used the third coordinate to obtain a matrix in the $(1,2)$ block outside the group of the pair. His net is closed, so the extra matrix is not a root element.

\section{The carpet and its subcarpets of rank one}

In the natural representation the Chevalley group of type $A_{m-1}$ is $\mathrm{SL}_m(K)$ with root elements $I+tE_{ij}$ \cite[\S3, example preceding Lemma~19]{St}. This is the universal group, and the maps to the other forms in Steinberg's construction preserve the root elements and have central kernel \cite[Corollary~5 to Theorem~4 and the discussion of $\mathrm{SL}_m$ following it]{St}. For $m=2,3$ a central matrix $C$ commutes with each $E_{ij}$, $i\ne j$, since it commutes with $I+E_{ij}$. Comparing column $j$ in $CE_{ij}=E_{ij}C$ gives $Ce_i=C_{jj}e_i$. Thus $C=zI$ with $z^m=1$. For $m=3$ we have $(z-1)^3=0$, so the center is trivial. For $m=2$ the center is $\{I,-I\}$.

\begin{lemma}\label{lem:carpet}
The six groups $A_{ij}$ are nonzero and form an elementary carpet.
\end{lemma}
\begin{proof}
Each is an additive subgroup of $K$ containing $x^2$. If a positive integral combination of two nonopposite roots is a root, some $e_k$ occurs with opposite signs, since otherwise the positive coefficients sum to at least two. Thus the roots, in some order, are $e_i-e_k,e_k-e_j$ with $i,k,j$ distinct. The coefficients at $i$ and $j$ force both multipliers to be $1$. With $[g,h]=ghg^{-1}h^{-1}$ we have
\[
 [x_{ik}(u),x_{kj}(v)]=x_{ij}(uv),
\]
since $E_{ik}E_{kj}=E_{ij}$ and the reverse product and all products of length three in these two units vanish. Reversing the order negates $uv$. Thus the conditions of 7.28 say precisely that $uv\in A_{ij}$ whenever $u\in A_{ik}$ and $v\in A_{kj}$. Two factors from $xR$ give a product in $x^2R$, contained in every $A_{ij}$. With $A_{12}$ as a factor the only possible targets are $A_{13}$ and $A_{32}$, both equal to $xR$, and $A_{12}\subseteq R$.
\end{proof}

\begin{lemma}\label{lem:pair}
Let $A\le (R,+)$ and $B\le (xR,+)$. In $\mathrm{SL}_2(K)$ put
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad
 L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\qquad
 H=\langle U(A),L(B)\rangle .
\]
Then $H\cap U(K)=U(A)$ and $H\cap L(K)=L(B)$. These equalities also hold for the images in $\mathrm{PSL}_2(K)$.
\end{lemma}
\begin{proof}
Inverses negate parameters. In a word for an element of $H$, combine adjacent letters of the same kind by adding their parameters, and delete identities. Each operation shortens the word, so we obtain the empty word or an alternating word with nonzero parameters.

Apply the letters from right to left to a nonzero column $(p,q)^t$ over $R$, with $\deg 0=-\infty$. If $\deg p\ge\deg q$, then $p\ne0$ and $L(b)$ gives
\[
 \deg(q+bp)=\deg b+\deg p>\deg p
\]
since $\deg b\ge1$. If $\deg q>\deg p$, then $U(a)$ gives
\[
 \deg(p+aq)=\deg a+\deg q\ge\deg q
\]
since $\deg a\ge0$. In both sums the second term has strictly higher degree than the first.

Start with $(1,0)^t$. A rightmost $U$ fixes it. The first $L$ makes the second coordinate nonzero. Each subsequent $U$ preserves it and restores $\deg p\ge\deg q$ for the next $L$. Thus an upper triangular element of $H$ can have no $L$ in its reduced word and belongs to $U(A)$. Starting with $(0,1)^t$, a rightmost $L$ fixes it. The first $U$ makes the first coordinate nonzero. Each subsequent $L$ preserves it and restores $\deg q>\deg p$ for the next $U$. Hence a lower triangular element of $H$ belongs to $L(B)$. The reverse inclusions hold by definition. A word mapping to the image of $U(t)$ or $L(t)$ is that matrix or its negative, hence triangular. The same argument therefore gives the projective assertion.
\end{proof}

For $i<j$ take $A=A_{ij}$ and $B=A_{ji}$ in Lemma~\ref{lem:pair}. Inserting the matrices on coordinates $(i,j)$ and fixing the remaining coordinate identifies $H$ with $\langle x_{ij}(A_{ij}),x_{ji}(A_{ji})\rangle$. Conjugation by the matrix interchanging the two coordinates interchanges $U$ and $L$ and preserves the center. This proves the assertions about the pairs in either order.

\section{The group of the carpet}

We use the third coordinate to move a signed power of $x$ between positions $12$ and $32$, lowering the exponent by one at each step. We arrange to reach $x$ at $32$, where it is allowed.

For $n\ge1$ put $b_n=x(-x)^{n-1}$, and let $i_n=1$ for even $n$ and $i_n=3$ for odd $n$. Then $b_1=x\in A_{32}$, and for $n\ge2$ we have $b_n\in x^2R\subseteq A_{i_n,2}$. A matrix with a given block on $(i,2)$ acts by that block in the indicated order and fixes the remaining coordinate.

\begin{lemma}\label{lem:block}
Let $n\ge1$ and let $M\in\mathrm{SL}_3(R)$ have block
\[
 \begin{pmatrix}a&b_n\\ c&d\end{pmatrix}
 \quad\text{on }(i_n,2).
\]
If $a=1+xy$ with $y\in xR$ and $c\in xR$, then $M\in\Gamma$.
\end{lemma}
\begin{proof}
We use induction on $n$. Put $i=i_n$ and $b=b_n$, so $ad-bc=1$. For $n=1$ we have $i=3$ and $b=x$. Right multiplication by $x_{2i}(-y)$ changes the first column of the block to $(1,c')^t$ with $c'=c-dy\in xR$. The determinant now gives $d=1+bc'$, so the resulting matrix is $x_{2i}(c')x_{i2}(b)$. All three transvections belong to $\Gamma$.

Let $n\ge2$, $k=i_{n-1}$ and $w=b_{n-1}$, so that $b=-xw$. Display the coordinates in the order $(i,2,k)$. Right multiplication by $x_{ik}(xd)x_{2k}(-xc)$ adds $xd$ times column $i$ and $-xc$ times column $2$ to column $k$. This gives $(x(ad-bc),0,1)^t=(x,0,1)^t$ in that column. Subtracting $y$ times this column from column $i$ gives
\[
 \begin{pmatrix}a&b&0\\c&d&0\\0&0&1\end{pmatrix}
 x_{ik}(xd)x_{2k}(-xc)x_{ki}(-y)
 =\begin{pmatrix}1&b&x\\c&d&0\\-y&0&1\end{pmatrix}.
\]
Clearing row $i$ and column $i$ off the diagonal gives
\[
 x_{2i}(-c)x_{ki}(y)
 \begin{pmatrix}1&b&x\\c&d&0\\-y&0&1\end{pmatrix}
 x_{i2}(-b)x_{ik}(-x)
 =\begin{pmatrix}1&0&0\\0&d-bc&-xc\\0&by&a\end{pmatrix}.
\]
Finally multiply on the right by $x_{k2}(w)$. The block on $(k,2)$ becomes
\[
 \begin{pmatrix}a&by+aw\\-xc&d-bc-xcw\end{pmatrix}
 =\begin{pmatrix}a&w\\-xc&d\end{pmatrix},
\]
since $a=1+xy$ and $b=-xw$. This block has determinant $1$ and $-xc\in xR$, so the resulting matrix belongs to $\Gamma$ by induction. All the multipliers with second index different from $2$ have parameters in $xR$. The other two have parameters $-b_n\in A_{i2}$ and $b_{n-1}\in A_{k2}$. Thus every multiplier is in $\Gamma$, so undoing the operations proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
It remains to compute $\Gamma\cap x_{12}(K)$. Put $T=x_{12}(1)x_{21}(x)$. Both factors belong to $\Gamma$. Multiplying the blocks on $(1,2)$ in characteristic three gives
\[
 T=\begin{pmatrix}1+x&1\\x&1\end{pmatrix},\qquad
 T^2=\begin{pmatrix}1+x^2&x-1\\x^2-x&1+x\end{pmatrix},\qquad
 T^3=\begin{pmatrix}1-x^2+x^3&x+x^2\\x^2+x^3&1+x^2\end{pmatrix}.
\]
To apply Lemma~\ref{lem:block}, we add a multiple of the first column of $T^3$ to the second. Put $a=1-x^2+x^3$ and $s=-x(1+x+x^2)$. The upper right entry of $T^3x_{12}(s)$ is $b_6$, since
\[
 a(1+x+x^2)=1+x+x^5,\qquad x+x^2+as=-x^6=b_6.
\]
The first column is unchanged, with $a=1+x(x^2-x)$ and $c=x^2+x^3$. The lower right entry is $1+x^2+cs\in R$, and the determinant is $1$. Since $i_6=1$, Lemma~\ref{lem:block} gives $T^3x_{12}(s)\in\Gamma$. Canceling $T^3$ gives $x_{12}(s)\in\Gamma$. Since $x^2+x^3\in A_{12}$ and $-x=2x$, we obtain
\[
 x_{12}(2x)=x_{12}(s)x_{12}(x^2+x^3)\in\Gamma .
\]
The map taking a polynomial to its coefficient of $x$ has kernel $A_{12}$ and sends $2x$ to $2$, a generator of $(\mathbb F_3,+)$. Thus $2x\notin A_{12}$ and $A_{12}$ together with $2x$ generates $(R,+)$. Since $x_{12}(u)x_{12}(v)=x_{12}(u+v)$, we get $x_{12}(R)\subseteq\Gamma$. Conversely, all generators and their inverses have entries in $R$, so $x_{12}(t)\in\Gamma$ implies $t\in R$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The matrix counterexample has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The declaration \texttt{Kourovka1546.counterexample} has no hypotheses. In $K=\mathbb F_3(x)$ it uses the groups of polynomials with zero linear coefficient at $12$ (in Lean, $(0,1)$) and zero constant term elsewhere.

It states that $x$ generates an infinite subfield, $\mathrm{SL}_3(K)$ has trivial center, the six groups are nonzero, and $uv\in A_{ij}$ for distinct $i,k,j$ and $u\in A_{ik}$, $v\in A_{kj}$. For each ordered pair $i\ne j$ and $t\in K$, the pair group contains the upper transvection of parameter $t$ exactly when $t\in A_{ij}$, and the lower one exactly when $t\in A_{ji}$. This holds on coordinates $(i,j)$ in $\mathrm{SL}_3(K)$, in $\mathrm{SL}_2(K)$ and in its quotient by its center. Finally, $x_{12}(t)\in\Gamma$ exactly when $t\in R$, and $x_{12}(2x)\in\Gamma\setminus x_{12}(A_{12})$. The interpretation in terms of Chevalley groups, their central maps and the commutator formula in 7.28 is outside the formalization. The files are available at \url{https://coldharvest.io/run/108} (ColdHarvest run 108, 2026-12-23).

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline with the counterexample, a degree argument for the upper root of the pair $12,21$, reduction modulo $x$ for the other five roots, and the use of the third coordinate to reduce a block.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run 108 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
Levchuk~\cite{Lev} and Koibaev~\cite{K12,K19} obtained the partial answers described in the introduction. We found no earlier answer to Problem 15.46 for arbitrary fields in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}